\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{16,68,105}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink]{hyperref}
\hypersetup{pdftitle={A deterministic 3.376866-competitive algorithm for online traveling repairpersons},
 pdfauthor={Nikita Miropolskiy}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\title{A deterministic \(3.376866\)-competitive algorithm\\
for online traveling repairpersons}
\author{\href{https://orcid.org/0009-0002-7493-5514}{Nikita Miropolskiy}}
\date{29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a deterministic algorithm for the online traveling repairperson
problem with positive request weights, any number of servers at a common
depot and an arbitrary metric. Its total weighted completion time is at
most \(3.376866\) times the offline optimum. A phase begins by minimizing
a capped objective on the active requests. Halfway through the shortest
possible phase, the algorithm chooses a common return deadline using
the requests that have appeared in the meantime. The proof uses a
finite probability law to certify this deterministic choice.
Two cumulative moments suffice to construct the law. We give a Lean
proof including the inequalities for the numerical constants.
\end{abstract}

\section*{Introduction}
Online routing for total completion time has two competing demands.
A server should reach the requests it already knows quickly, yet a long
trip can leave it far from the next group of arrivals. For example, a
server about to reach a remote point may learn of many requests at the
depot. A phase that commits to a return time before departure loses
the opportunity to respond to this information.

Bienkowski, Kraska and Liu~\cite{bkl} obtained a deterministic factor
of \(4\) through auxiliary schedules and a factor-revealing linear
program. Maharjan and Sharma~\cite{ms} give a deterministic factor of
\(3.877\) for arbitrary metrics. We study the deterministic question
posed on aiXiv~\cite{problem}. Our bound applies without a restriction
on the release pattern or the relative weights. We make no claim
of polynomial running time.

Our algorithm separates two decisions. A capped route objective fixes the
initial motion, so each server can leave immediately at a phase start.
The later choice of a deadline trades the value of finishing planned
visits against the cost of waiting for another phase. We derive this
tradeoff by comparing the change in a credit balance with an observable
score. The analysis then constructs a separate finite averaging law for
each set of score thresholds. Only a deterministic maximization over
finitely many breakpoints is needed during execution.

\section{Model and result}\label{sec:model}

Let \(k\ge 1\) servers start at time zero at a common depot \(o\) in a
metric space. The travel time at unit speed equals the distance.
Servers may wait and may turn back along a partially traversed leg.
Each request \(i\) in a finite input reveals its location \(x_i\) and
weight \(w_i>0\) at its release time \(a_i\ge 0\). Its completion time
\(C_i\) is the first visit by any server at or after \(a_i\).
We minimize \(\sum_i w_i C_i\). Write
\[
 d_i=\operatorname{dist}(o,x_i),\qquad
 \delta_{ij}=\operatorname{dist}(x_i,x_j),\qquad
 \tau_i=\max\{a_i,d_i\}.
\]
Call \(\tau_i\) the activation time. The request is known by then and
cannot be served earlier. The algorithm records a designated visit,
called a \emph{mark}, for each request. A visit before the mark can only
decrease the actual cost.

\begin{theorem}\label{thm:competitive}
For every \(k\ge 1\) and every metric, the deterministic online algorithm
below serves every request and satisfies
\[
  \sum_i w_i C_i \le 3.376866\,\mathrm{OPT},
\]
where \(\mathrm{OPT}\) is the minimum offline cost. Computation takes
no time in this model. The route optimization may take exponential time.
\end{theorem}

We use the following description of a schedule on a finite request set.
Assign each request a server and an appointment time \(y_i\). Given
lower bounds \(\ell_i\ge d_i\), impose
\begin{equation}\label{eq:appointments}
 y_i\ge\ell_i,\qquad
 |y_i-y_j|\ge\delta_{ij}\quad\text{on each common server}.
\end{equation}
These conditions are necessary by the speed limit. They are sufficient
by visiting the appointments on each server in increasing time order
and waiting as needed. Simultaneous appointments on a server have
distance zero. For \(\ell_i=\tau_i\) the minimum weighted appointment
cost equals \(\mathrm{OPT}\). Indeed, actual completion times give
feasible appointments, and following any feasible appointments serves
the requests by those times. Fix optimal offline times \(C_i^*\).

For completeness, every nondecreasing objective in the appointment
times admits a minimum among finitely many candidates. Enumerate the
assignments and orders. In each order take the earliest allowed time
\[
 y_i=\max\bigl(\{\ell_i\}\cup
   \{y_j+\delta_{ji}: j\text{ precedes }i\text{ on its server}\}\bigr).
\]
Induction down each list shows feasibility and coordinatewise
minimality for that order. Fix deterministic tie breaking throughout,
using only the labels and data of the requests being scheduled.

\section{The phase rule}\label{sec:rule}

All decimal constants are exact. Set
\[
 B=2.376866,\quad K=B+1,\quad V=0.0326,\quad s=0.55966,
 \quad \eta=1-2/B .
\]
Write \([v]_+=\max\{v,0\}\). Mark zero-time activations at the depot
immediately. Wait there until the first positive activation, which
starts the first phase. A revealed request with a future activation
can simply be held until its activation time. If no such activation occurs, the marks are
complete. All servers are at the depot at the start \(H>0\) of each
phase.

\paragraph{Plan at time \(H\).}
Let \(U\) be the unmarked requests with \(\tau_i\le H\).
Measure elapsed times and distances in units of \(H\). For a request
in \(U\), write \(d=d_i/H\in[0,1]\). Define
\begin{align*}
 m(d)&=\max\{1,\min\{1+\eta(1-d),\,2-(1+V)/B-d\}\},\\
 P(d)&=\min\{B/2-1,\,[V+2B(d-1/2)-B[d-1/2]_+]_+\},\\
 b(d)&=m(d)-(B-1-P(d))/B,\qquad t(d)=\max\{2s-d,d\},\\
 W_d(c)&=B\bigl(\min\{c,m(d)\}-\min\{c,b(d)\}\bigr)+\min\{c,t(d)\}.
\end{align*}
Choose appointments at elapsed times \(Hc_i\) satisfying
\eqref{eq:appointments} on \(U\) with \(\ell_i=d_i\), minimizing
\[
 \sum_{i\in U} w_i W_{d_i/H}(c_i).
\]
Since \(b(d)\le m(d)\), each \(W_d\) is nondecreasing and the finite
enumeration above suffices. Start following this plan. A server that
finishes early waits at its last point until the decision below.

\paragraph{Decision at time \(3H/2\).}
For \(1/2\le u\le 1\) put \(r=1+2u\). The candidate next start is
\(R=rH\). A request in \(U\) with \(c=c_i\) qualifies for a mark if
\begin{equation}\label{eq:mark}
 c\le m(d)\qquad\text{and}\qquad c+d\le 2u .
\end{equation}
Form the set \(N=\{i:H<\tau_i\le 1.27H\}\) and the score
\begin{align*}
 D_u(d)&=[B(1+d)-r(B-V)]_+,\\
 g_i(u)&=W_d(c)+P(d)-
  \begin{cases}
   c,&\text{if \eqref{eq:mark} holds},\\
   t(d)+2u+D_u(d),&\text{otherwise},
  \end{cases}\\
 \psi_u(e)&=Be-r-[2Be-r(B-V)]_+,\\
 S(u)&=\sum_{i\in U} w_i g_i(u)
          +\sum_{i\in N} w_i\psi_u(\tau_i/H).
\end{align*}
Choose the least maximizer of \(S\). All requests in \(N\) are known
by the decision time. The score is affine between the endpoints,
mark thresholds and zeros of the affine expressions inside positive
parts. At a mark threshold the change from the left limit in \(g_i\)
is \(t(d)+2u+D_u(d)-c\ge 0\), since \(c+d=2u\).
Thus each endpoint value dominates the adjacent limits. The least
maximizer is among these finitely many candidates, also when the
maximum is constant on an interval.

\paragraph{Execution.}
Mark all qualifying requests at their appointments \(H(1+c_i)\).
Every appointment with \(c_i\le 1/2\) qualifies for every \(u\), since
\(d\le c_i\) and \(m(d)\ge1\). Hence the plan up to the decision time
is independent of the decision. If a server has a later qualifying
appointment, it follows the original plan through the last such
appointment, passing any intervening requests as planned. It then
returns directly to the depot, reaching it by \(R\) in view of
\eqref{eq:mark}. Otherwise
it can retrace its motion since \(H\) in at most \(H/2\) time and so
return by \(2H\le R\). The servers wait at the depot until \(R\).
The rule also applies to empty lists and to \(U=\varnothing\).

\section{Credit for one phase}\label{sec:credit}

For a marked request let \(M_i\) be the absolute time of its mark.
At the start \(H\) define the credit
\[
 \Gamma_H=\sum_i w_i
 \begin{cases}
  K C_i^*-M_i,& i\text{ marked},\\
  B\min\{C_i^*,Hb(d_i/H)\}-H(1+P(d_i/H)),&i\in U,\\
  0,&\tau_i>H.
 \end{cases}
\]
The offline times occur only in the analysis. We will show that this
credit starts nonnegative and increases by at least \(H S(u)\) in
a phase with parameter \(u\).

We first collect some consequences of the definitions. Put
\(h=1-(1+V)/B\), so \(1/2<s<h<1\). For \(0\le d\le1\),
\begin{equation}\label{eq:shapes}
 m(d)\ge1,\qquad m(d)+d\le2,\qquad b(d)\le t(d)\le m(d).
\end{equation}
Indeed, \(m(d)\le 1+\eta(1-d)\), and both affine branches of \(m\)
are at least \(2s-d\) since \(1+\eta\ge2s\) and \(1+h\ge2s\).
For \(d\le1/2\), \(P(d)\le V\) and \(m(d)\le1+h-d\), whence
\(b(d)\le1-d\le t(d)\). For \(d\ge1/2\),
\[
 m(d)=1+[h-d]_+,\qquad
 P(d)=B/2-1-B[h-d]_+,\qquad b(d)=1/2\le d .
\]

\begin{lemma}\label{lem:activation}
At any phase start \(H\), an active unmarked request with
\(z=\tau_i/H\) contributes at least
\[
 w_i H \min\{Bz-1,\,[B-1-V-Bz]_+\}
\]
to the credit.
\end{lemma}
\begin{proof}
Divide by \(w_iH\). Since \(d_i/H\le z\le C_i^*/H\), \(P\) is
nondecreasing, \(m\) is nonincreasing and \(Bb-P=Bm-B+1\), the
contribution is at least
\[
 \min\{Bz-1-P(z),\,B(m(z)-1)\}.
\]
For \(z\le1/2\) the first term is
\(\min\{Bz-1,B-1-V-Bz\}\). In the second term the branch
\((B-2)(1-z)\) is at least \(Bz-1\), and the other affine branch
is \(B-1-V-Bz\ge0\). For \(z\ge1/2\) the second term is
\([B-1-V-Bz]_+\le B/2-1-V\), while the first is at least \(B/2-1-V\).
\end{proof}

Initially each request in \(U\) has \(z=1\). By Lemma~\ref{lem:activation}
its contribution is nonnegative. The zero-time marks also give
nonnegative credit, so \(\Gamma_H\ge0\).

\begin{lemma}\label{lem:transfer}
For \(0\le d\le1\) and \(r=1+2u\in[2,3]\),
\[
 rP(d/r)+B[m(d)-r b(d/r)]_+\le D_u(d).
\]
\end{lemma}
\begin{proof}
The left side is the maximum of \(rP(d/r)\) and
\(Bm(d)-r[Bm(d/r)-B+1]\). Since \(d/r\le1/2\), the first is
\([2Bd-r(B-V)]_+\le D_u(d)\), and
\[
 r[Bm(d/r)-B+1]
 =\min\{r(B-1)-(B-2)d,\,r(B-V)-Bd\}.
\]
The first branch is at least \(Bm(d)\) by \(r\ge2\) and
\(m(d)\le1+\eta(1-d)\). For the other branch,
\[
 Bm(d)+Bd\le\max\{B(1+d),\,2B-1-V\},\qquad
 2B-1-V\le r(B-V).
\]
Subtracting \(r(B-V)\) proves the bound.
\end{proof}

\begin{proposition}\label{prop:step}
For each candidate \(u\), the marks and next start \(R=rH\) satisfy
\(\Gamma_R-\Gamma_H\ge H S(u)\).
\end{proposition}
\begin{proof}
For an old request \(i\in U\) write \(x=C_i^*/H\) and abbreviate
\(b=b(d),\,m=m(d),\,P=P(d),\,t=t(d)\). In units of \(w_i H\) the
credit gain for a mark is
\[
 Kx-B\min\{x,b\}+P-c \ \ge\ W_d(x)+P-c .
\]
For a deferred request the gain is
\begin{align*}
 &B\bigl(\min\{x,r b(d/r)\}-\min\{x,b\}\bigr)+P-2u-rP(d/r)\\
 &\hspace{15mm}\ge W_d(x)+P-t-2u-D_u(d).
\end{align*}
Here replacing \(r b(d/r)\) in the first minimum by \(m\) can
increase it by at most \([m-r b(d/r)]_+\). Apply
Lemma~\ref{lem:transfer} and \(\min\{x,t\}\le t\).
In either case the gain is at least \(g_i(u)+W_d(x)-W_d(c)\).
Restrict the offline appointments to \(U\). With their original
times measured from zero they satisfy the plan constraints
\eqref{eq:appointments} with lower bounds \(d_i\). Thus the weighted
sum of the differences \(W_d(x)-W_d(c)\) is nonnegative by the
choice of the plan.

For a request with \(H<\tau_i\le R\), put \(e=\tau_i/H\).
Lemma~\ref{lem:activation} at \(R\) gives a gain in units of \(w_i H\)
of at least
\[
 \min\{Be-r,\,[(B-1-V)r-Be]_+\}\ge\psi_u(e).
\]
For \(e>1.27\) this minimum is nonnegative since \(1.27B>3\ge r\).
All of \(N\) activate by \(R\). Earlier marks and requests activating
after \(R\) have unchanged credit. Summation proves the claim.
\end{proof}

If every phase admits some \(u\) with \(S(u)\ge0\), maximization
and Proposition~\ref{prop:step} maintain \(\Gamma_H\ge0\).
An unmarked active request contributes at most
\(w_i(KC_i^*-H)\), and all other contributions are at most
\(w_i KC_i^*\). Hence
\[
 0\le\Gamma_H\le K\,\mathrm{OPT}-H\sum_{i\in U}w_i .
\]
Since \(R\ge2H\), phase starts grow without bound. After the last
activation the credit inequality
excludes any request remaining unmarked forever, since its weight is
positive. Finiteness gives a start at which all are marked and then
\(\sum_i w_i C_i\le\sum_i w_i M_i\le K\,\mathrm{OPT}\).
The resulting marks satisfy \eqref{eq:appointments} with
\(\ell_i=\tau_i\), since every phase starts and ends at the depot.
Their cost bound thus holds against every feasible offline assignment.
This reduces Theorem~\ref{thm:competitive} to the score bound.

\section{Averaging over return times}\label{sec:average}

We use a probability law only to prove existence of a good decision.
For a finite law on \([1/2,1]\), with random parameter \(u\), write
\[
 F(z)=\Pr(u\le z),\qquad L(z)=\mathbb E[2u\,\mathbf 1_{\{u\le z\}}],
 \qquad J(z,d)=\mathbb E[D_u(d)\,\mathbf 1_{\{u\le z\}}].
\]
In particular, for \(1/2\le z\le1\) the positive part in \(D_u(z)\)
vanishes when \(u>z\). Writing \(X(z)=(B(1+z)/(B-V)-1)/2\) gives
\begin{equation}\label{eq:debt-moments}
 J(z,z)=\mathbb E D_u(z)
       =(V+Bz)F(X(z))-(B-V)L(X(z)).
\end{equation}
Indeed \(X(z)\le z\) since \(V\le(B-2V)z\), and precisely the
parameters \(u\le X(z)\) give a nonnegative expression inside the
positive part. Both cumulative quantities vanish below \(1/2\).

Set \(q=0.788\) and define
\begin{align*}
 T(z)&=\min\{B(2z-1)+V,\,Bz-1\},\\
 A(z)&=B(2z-1)+V-2[z-s]_+-2(s-z)F(z)-L(z),\\
 C(z)&=T(z)-L(z)-J(z,z).
\end{align*}

\begin{proposition}\label{prop:averaging}
Suppose that for each finite \(Z\subseteq[1/2,1]\) containing \(1\)
there is a finite probability law on \([1/2,1]\) satisfying
\begin{align}
 A(z)&\ge0 &&(z\in Z),\label{eq:cond-A}\\
 C(z)&\ge0 &&(z\in Z,\ z\ge s),\label{eq:cond-C}\\
 (B-V)(2q F(q)-L(q))&\le B(1.27-1).\label{eq:cond-fresh}
\end{align}
Then every phase has \(\max_u S(u)\ge0\).
\end{proposition}

\begin{proof}
Take \(Z\) to consist of \(1\) and all values
\(z=(c_i+d_i/H)/2\) in \([1/2,1]\) from \(U\). Use a single law
for this set throughout the phase.

\paragraph{New requests.}
Since \(T(1)=B-1\), equation~\eqref{eq:debt-moments} gives
\(\mathbb E\psi_u(1)=C(1)\ge0\). Put \(e_0=1.27\).
The choice \(q>Be_0/(B-V)-1/2\) implies
\[
 [2Be_0-(1+2u)(B-V)]_+\le 2(B-V)[q-u]_+ .
\]
Using \(\psi_u(1)\le B-r\) therefore gives
\[
 \mathbb E\psi_u(e_0)-\mathbb E\psi_u(1)
   \ge B(e_0-1)-(B-V)(2q F(q)-L(q))\ge0 .
\]
Each \(\psi_u(e)\) is concave in \(e\), so its mean is nonnegative
on \([1,e_0]\).

\paragraph{Old requests.}
Fix \(i\in U\) and again suppress the argument \(d\) of the phase
functions. If \(c>m\), the request is deferred for all \(u\), and
\eqref{eq:shapes} gives
\[
 g_i(u)=B-r-D_u(d)\ge B-r-D_u(1)=\psi_u(1).
\]
Now suppose \(c\le m\) and put \(z=(c+d)/2\). By \eqref{eq:shapes},
\(d\le z\le1\). When \(z\le1/2\) the request always qualifies and
\(c\le1-d\le t\), so \(g_i(u)=B[c-b]_++P\ge0\).

In the remaining case \(z>1/2\) we have \(c\ge b\). For \(d\le1/2\)
this follows from \(c>1-d\), and otherwise from \(c\ge d\).
Replacing the mark at \(u=z\) by a deferral in the score can only
lower it. This convention permits an atom at the threshold.
Using \(Bb=Bm-B+1+P\) and \(c=2z-d\) gives
\begin{align}
 \mathbb E g_i(u)&\ge G_z(d),\label{eq:old-mean}\\
 G_z(d)&=B(c-m)+B-1-[c-t]_+
                -(t-c)F(z)-L(z)-J(z,d).\notag
\end{align}
Indeed the score for a mark is \(B(c-m)+B-1-[c-t]_+\), and the loss
for \(u\le z\) is \(t-c+2u+D_u(d)\).

Regard the formula for \(G_z(d)\) as a function on \(0\le d\le z\)
with \(z\) fixed, whether or not \(2z-d\le m(d)\).
For \(d\le s\), \(D_u(d)=0\) because \(B(1+s)\le 2(B-V)\).
Also \(c-t=2(z-s)\) and \(m+d\le1+h\). Substitution gives
\(G_z(d)\ge A(z)\).
For \(s\le d\le z\) we have
\[
 t=d,\qquad c\ge t,\qquad m+d=\max\{1+d,1+h\}.
\]
Thus \(G_z\) is concave on this interval. The term \(-B(m+d)\)
is concave, \(J(z,d)\) is convex in \(d\), and all remaining terms
are affine. The endpoint \(s\) was just treated. At \(d=z\) we have
\(c=t=z\) and
\[
 G_z(z)=\min\{B(2z-1)+V,\,Bz-1\}-L(z)-J(z,z)=C(z).
\]
Conditions \eqref{eq:cond-A} and \eqref{eq:cond-C} now imply
\(\mathbb E g_i(u)\ge0\) in every case. Summing with the positive
weights gives \(\max_u S(u)\ge\mathbb E S(u)\ge0\).
\end{proof}

\section{Constructing the averaging law}\label{sec:certificate}

\begin{lemma}\label{lem:discrete}
Let \(F,L\) be real functions on \([1/2,1]\) with
\(0<F(1/2)=L(1/2)\) and \(F(1)\ge1\). Suppose that whenever
\(1/2\le x<y\le1\) the increments \(\Delta F=F(y)-F(x)\) and
\(\Delta L=L(y)-L(x)\) satisfy
\begin{equation}\label{eq:step}
  \Delta F>0,\qquad 2x\Delta F<\Delta L\le2y\Delta F .
\end{equation}
For every finite set of thresholds in this interval there is a probability
law whose cumulative moments there are \(F/F(1)\) and \(L/F(1)\).
\end{lemma}
\begin{proof}
Include both endpoints and sort the thresholds. Place mass \(F(1/2)\)
at \(1/2\). For each consecutive pair \(x,y\), put mass \(\Delta F\)
at \(\Delta L/(2\Delta F)\in(x,y]\). At every threshold the masses
and their doubled first moments telescope. Divide by \(F(1)\).
\end{proof}

We now use \(F,L\) for the \emph{unnormalized} functions of the lemma.
Extend them by zero below \(1/2\). Define \(J(z,z)\) using the
right side of \eqref{eq:debt-moments}. We will check the three
conditions of Proposition~\ref{prop:averaging} on their full intervals
before normalization.

\paragraph{Initial interval.}
The first inequality can hold with equality up to a point close to
where the second becomes tight. Put
\[
 a=\frac{V}{2s},\qquad c_0=0.5729339,\qquad z_0=1-2V/B .
\]
Here \(1/2<s<h<c_0<q<z_0<1\), and \(X(1)<s\).
On \(1/2\le z\le c_0\) take
\begin{align}
 F(z)&=(B+a)\exp((z-1/2)/s)-B
       -[\exp((z-s)/s)-1]_+,\label{eq:initF}\\
 L(z)&=B(2z-1)+V-2[z-s]_+-2(s-z)F(z).\label{eq:initL}
\end{align}
Then \(A=0\) and \(F(1/2)=L(1/2)=a>0\).
To verify \eqref{eq:step}, take \(x<y\) in one of the pieces separated
by \(s\). Put \(d=B\) in the first piece and \(d=B-1\) in the second.
The positive function \(F(z)+d\) is a constant times \(\exp(z/s)\).
The inequalities \(\exp(v)>1+v\) for \(v\ne0\), applied at both
signs of \((y-x)/s\), give
\[
 (y-x)(F(x)+d)\le s\Delta F<(y-x)(F(y)+d).
\]
Substitution in \eqref{eq:initL} gives \eqref{eq:step}. The increment
bounds on adjacent intervals add to give the bounds on their union.

For \(s\le z\le c_0\) we have \(X(z)<1/2\) and \(J(z,z)=0\).
We use the endpoint checks \(F(c_0)<1\) and
\(L(c_0)\le Bc_0-1\) below. The first branch of \(T(z)-L(z)\)
is \(2(z-s)(1-F(z))\ge0\). For the second branch observe that
\[
 L(c_0)-L(z)\ge 2(B-1)(c_0-z)\ge B(c_0-z)
\]
by monotonicity of \((z-s)F(z)\). Thus \(C(z)\ge0\).

\paragraph{A convex obstruction.}
Although \(F,L\) still have to be specified beyond \(c_0\), the
function \(J(z,z)\) for \(z\le1\) already depends only on their
initial piece. It is convex. In fact, writing
\(D(z,y)=(V+Bz)F(y)-(B-V)L(y)\), we have
\begin{equation}\label{eq:support}
 J(z,z)=\max\bigl(\{0\}\cup\{D(z,y):1/2\le y\le s\}\bigr).
\end{equation}
To see this, use \(V+Bz=2(B-V)X(z)\).
If \(X(z)<1/2\), then \(L(y)\ge F(y)\) by \eqref{eq:step},
so all the terms are nonpositive. Otherwise \eqref{eq:step} between
\(y\) and \(X(z)\) gives \(D(z,y)\le D(z,X(z))\) in either order.
Taking \(y=1/2\) shows that the maximum is nonnegative.
Now \eqref{eq:support} is a maximum of affine functions of \(z\).
In particular \(J(z,z)=0\) up to \(z_0\).

\paragraph{Logarithmic pieces.}
Take nodes \(c_0,q,z_0,z_1,\ldots,z_8\), where
\(z_i=z_0+i(1-z_0)/8\) and \(z_8=1\).
On each successive interval \([x,y]\) choose a constant slope
\(0<p\le B\) and set
\begin{equation}\label{eq:extend}
 L(z)=L(x)+p(z-x),\qquad F(z)=F(x)+\tfrac p2\log(z/x).
\end{equation}
For \(x\le v<w\le y\), the inequalities
\(v\log(w/v)<w-v\le w\log(w/v)\) prove \eqref{eq:step}.
The difference
\[
 A(z)-A(x)=(2B-2-p)(z-x)+2(z-s)(F(z)-F(x))+2(z-x)F(x)
\]
is nonnegative. Also \(T(z)=Bz-1\) beyond \(c_0>h\).
By \eqref{eq:support}, \(C\) is concave on each piece. Thus checking
\(C\ge0\) at the nodes suffices.

The first two slopes equal \(B\). On the remaining intervals use
the rational slopes in Table~\ref{tab:slopes}. A slope close to
\(B\) minus the secant slope of \(J(z,z)\) keeps the slack in \(C\)
nearly constant. The table specifies the slopes exactly, so this
observation is needed only to motivate their choice.

\begin{table}[ht]
\centering
\caption{Slopes of \(L\) and lower bounds on the accumulated mass.
The slope in row \(i\) applies on \([z_{i-1},z_i]\).}
\label{tab:slopes}
\begin{tabular}{rrr}
\toprule
\(i\)&\(10^{10}p\)&Lower bound on \(F(z_i)\)\\
\midrule
1 & 22987499233 & 0.972944332137\\
2 & 22809325215 & 0.976944007484\\
3 & 22630596935 & 0.980898473817\\
4 & 22451312668 & 0.984807949214\\
5 & 22271470684 & 0.988672649181\\
6 & 22091069250 & 0.992492786697\\
7 & 21910106624 & 0.996268572231\\
8 & 21728581061 & 1.000000213776\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Endpoint checks.}
Here are the details for reproducing the rational comparisons.
For \(0\le t\le1\) and \(n\ge1\) set
\(E_n(t)=\sum_{i=0}^{n-1}t^i/i!\). Then
\[
 E_n(t)\le \exp(t)\le E_n(t)+\frac{(n+1)t^n}{n!\,n}.
\]
The upper bound follows by summing the tail with successive ratios
at most \(1/(n+1)\). Use \(n=10,8\) for the respective exponentials
in \eqref{eq:initF} at \(c_0\). For a logarithm \(\log(y/x)\)
verify bounds \(u,v\) by checking \(\exp(u)\le y/x\le\exp(v)\).
Use \(n=12\) for the first two logarithms and \(n=5\) for the
remaining eight. For \(J(z_i,z_i)\), substitute \(X(z_i)\) in
\eqref{eq:initF}--\eqref{eq:initL} and use \(n=8\).
All the rational witnesses, including the two bounds on each logarithm,
are given in the proof file \texttt{Numerical.lean}.

The resulting comparisons give
\begin{align*}
 0.340015435095 &\le F(c_0)\le0.340015435100,\\
 0.361787076082 &\le L(c_0)\le0.361787076083,\\
 F(q)&\le0.718801996444,\qquad L(q)\ge0.872970376924 .
\end{align*}
At \(c_0,q,z_0,\ldots,z_8\) the upper bounds for \(L(z)+J(z,z)\)
are below \(Bz-1\) by more than \(3\cdot10^{-8}\).
Table~\ref{tab:slopes} gives \(F(1)>1\).
Finally \(F(q)\le0.721\) and \(L(q)\ge0.871\) imply
\eqref{eq:cond-fresh} by substitution.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:competitive}]
Given \(Z\) as in Proposition~\ref{prop:averaging}, apply
Lemma~\ref{lem:discrete} to \(Z\cup\{q\}\) and all \(X(z)\ge1/2\)
for \(z\in Z\). This matches every moment used in the three
inequalities, up to a common factor \(1/F(1)\).
Each inequality is affine in the moments and holds for zero moments
as well. Hence multiplication by this factor in \((0,1]\) preserves
all three inequalities. Proposition~\ref{prop:averaging} gives a
nonnegative maximizing score in every phase. The credit argument
in Section~\ref{sec:credit} proves termination and the stated bound.
\end{proof}

\section{Code and formal verification}\label{sec:code}

The \href{https://github.com/nikat/ai-math-results/tree/ea217aa888bdbe3d7e23be4c8d443b1a250b33ff/results/online-trp}{proof revision}
uses Lean 4.37.1 and the Mathlib revision pinned in the Lake manifest.
The main declaration is \texttt{OnlineTRP.online\_competitive}.
Table~\ref{tab:lean} uses names relative to \texttt{OnlineTRP}.
Run the following commands in the directory linked above.
\begin{verbatim}
lake exe cache get
lake build
make check
make replay
\end{verbatim}

\begin{table}[ht]
\centering
\caption{Correspondence between the proof and the Lean declarations.}
\label{tab:lean}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Declaration\\
\midrule
Optimal plan and least maximizing cut & \texttt{chooseRoute\_optimal}, \texttt{chooseCut\_spec}\\
Information at departure & \texttt{Instance.Agrees.at\_start}\\
Information at the decision & \texttt{Instance.Agrees.at\_checkpoint}\\
Turnaround and return feasibility & \texttt{Instance.stop\_spec}, \texttt{Instance.prefix\_returns}\\
Each mark is a visit & \texttt{Instance.witnessed}\\
Lemmas~\ref{lem:activation} and~\ref{lem:transfer} & \texttt{activation}, \texttt{transfer}\\
Proposition~\ref{prop:step} & \texttt{credit\_step}\\
Proposition~\ref{prop:averaging} & \texttt{exists\_good\_cut}\\
Lemma~\ref{lem:discrete} & \texttt{Certificate.discretize}\\
Extension and finite law & \texttt{Certificate.extend}, \texttt{Certificate.hasCutLaws}\\
Termination and mark cost & \texttt{Instance.terminates}, \texttt{metric\_competitive}\\
First service and Theorem~\ref{thm:competitive} & \texttt{Instance.first\_le\_mark}, \texttt{online\_competitive}\\
\bottomrule
\end{tabular}
\end{table}

The formal model uses the appointment constraints
\eqref{eq:appointments} and time budgets for retracing or returning
directly. The metric may even be a pseudometric.
The proof checks equal decisions for identical revealed data, including
the actual appointment prefixes, and compares the completed marks with
every feasible offline schedule. It also bounds the infimum of visit
times at or after release for any visit record containing the executed
appointments. Thus incidental visits are allowed. Continuous spatial
coordinates along the edges are unnecessary in this travel model.
The route selector uses classical choice on a finite set with unseen
data masked. This is a mathematical specification of the algorithm.
No running time guarantee is part of the theorem.

The Python generator proposes rational witnesses. Lean independently
checks them using real inequalities and exact arithmetic.
The probability laws are internal to the proof. The main theorem has
no assumption about the success of a numerical search or the existence
of a good cutoff.

\paragraph{Contributions.}
OpenAI ChatGPT and Codex did most of the research work, including the phase rule, the credit argument, the search for constants, the Lean formalization and the manuscript, under the direction of Nikita Miropolskiy.

\end{document}